%% file: Markov_Uniqueness_v1.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,graphicx,lmodern,microtype,xcolor,geometry,fancyhdr,booktabs,hyperref}
\definecolor{navy}{HTML}{122F45}\definecolor{sea}{HTML}{006E65}
\hypersetup{colorlinks=true,urlcolor=sea,citecolor=sea,linkcolor=sea,pdftitle={Uniqueness of the first 2.3867 times ten to the power 268 Markov numbers},pdfauthor={Elleard Felix Webster Heffern}}
\newcommand{\parthead}[1]{\section{\texorpdfstring{\color{navy}#1}{#1}}}
\newcommand{\lead}[1]{\par\medskip\noindent\textsf{\bfseries\color{sea}#1}\enspace}
\newcommand{\plate}[3]{\par\medskip\noindent\begin{minipage}{\linewidth}
\includegraphics[width=\linewidth]{#1_v1.pdf}\par\vspace{6pt}
\refstepcounter{figure}\label{fig:#1}\small\textsf{\bfseries\color{sea}Figure \thefigure.\enspace #2}\enspace #3\end{minipage}\par\medskip}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\area}{\mathcal D}
\newcommand{\hexid}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\begin{document}
\thispagestyle{empty}
\noindent{\color{sea}\sffamily\small\bfseries NUMBER THEORY\hfill PREPRINT\quad / \quad VERSION 1}\par
\noindent{\color{navy}\rule{\linewidth}{.7pt}}
\begin{center}
{\LARGE\bfseries\color{navy}Uniqueness of the first \(2.3867\times10^{268}\)\\[4pt] Markov numbers\par}
\vspace{9pt}
{\large Elleard Felix Webster Heffern}\\[4pt]
Independent researcher\quad$\cdot$\quad\href{https://orcid.org/0009-0000-8831-0289}{ORCID 0009-0000-8831-0289}\\[10pt]
\textit{for Tian, Mom, and Dad}
\end{center}
\lead{Abstract.}We give a computer-assisted proof of uniqueness for positive Markov triples whose largest entry \(M\) satisfies \(\operatorname{arcosh}(3M/2)\le 2^{447}\). An exact correction at each mediant lets a lattice calculation follow both branches of a subdivision. Signed interpolation bounds confine any collision to a short vector. A volume test handles most pairs of sectors, with exact enumeration for the remainder. A separate count of primitive points gives the initial rank. The calculation uses the fine mesh of Fang, Li, Liao, Lu and Tang and requires no previously computed pair decisions.

\parthead{The finite assertion}
A Markov triple here is a nondecreasing positive integral solution of
\begin{equation}
 x^2+y^2+M^2=3xyM,\qquad x\le y\le M.
\end{equation}
A Markov number is a maximum \(M\) of such a triple. Count distinct values in increasing order, starting at 1. Write
\begin{equation}\label{eq:height}
 Q_M=\frac{3M+\sqrt{9M^2-4}}2,\qquad F_M=\log Q_M,\qquad H=2^{447}.
\end{equation}
All unmarked logarithms are natural. Thus \(F_M=\operatorname{arcosh}(3M/2)\).
\begin{theorem}\label{main}
For each Markov number \(M\) with \(F_M\le H\) there is just one such triple. There are more than \(2.38679645\times10^{268}\) distinct Markov numbers in this range.
\end{theorem}
The exact integer cutoff is \(\lfloor(e^H+e^{-H})/3\rfloor\). No expansion of this integer is necessary. The first assertion is injectivity of labels on a finite set of sites. Only after proving it do we count sites toward the second assertion. The full uniqueness conjecture remains outside the scope of the theorem.

\clearpage
\parthead{From a finite search to a height bound}
Markoff's forms and Frobenius's question \cite{markoff,frob} lead to several different measures of progress. Prime powers are a special family \cite{lang}. A density statement such as Chen's \cite{chen} allows exceptions in an initial segment. Zagier \cite{zag} counts solutions, so an asymptotic for triples alone cannot settle how often their maxima agree.

\plate{Ranks}{Initial ranks and logarithmic heights.}{Panel A gives reported lower ranges in increasing order of distinct values \cite{tan,mer,alg,doan4,paired}. Panel B compares the parameter in \cite[Prop.~20.1]{fang} to \eqref{eq:height}. The hypotheses and conclusions of the two spacing tests differ. No earlier rank was inferred by squaring a plotted height.}
The exhaustive computations of Tan and Zhang \cite{tan} and the author's Farey study \cite{mer} provide useful small-scale checks. The starting points for the present investigation were Doan's work and the author's decillion calculation \cite{alg}. The latter used 1,273 intervals and 810,901 unordered comparisons. Its key economy was to bound many sites at once by a calculation on their endpoints.

\clearpage
\lead{Which results are being compared?}Doan's versions need to be distinguished. Versions 1 and 2 \cite{doan12} give bounded multiplicity under a rational \(abc\) hypothesis with one exponent between 1 and \(4/3\). Version 3 \cite{doan3} treats eventual uniqueness under a truncated Vojta hypothesis. Version 4 \cite{doan4} combines conditional arguments involving Vojta and Tyszka with a separate unconditional finite calculation. The latter, Theorem 4 and Corollary 5, credits the lattice method of \cite{alg} and gives the \(6.96\times10^{81}\) entry in Figure~\ref{fig:Ranks}. Version 5 \cite{doan5} invokes explicit height theorems of Alp\"oge and collaborators for a bound on possible exceptions at the large end. No upper bound on exceptions is needed below.

The trillion-value computation \cite{mer} used magnitude bands, Farey addresses and certified matrix bounds. Its correctness was independent of its Meridian collision theorems. The decillion verifier and its replay files \cite{alg} made it practical to replace individual comparisons of values by lattice tests on intervals.

The author's \emph{Paired covers} \cite[Appendix A]{paired} reports a finite rank exceeding \(1.84063145\times10^{147}\). Its other direction of inquiry, bounding a hypothetical repeated maximum from above, plays no role in the present count.

\lead{The closest computational precedent.}Fang, Li, Liao, Lu and Tang \cite[\S20 and Appendix A]{fang} report, for different primitive sites of heights at most \(H_0\), the separation
\begin{equation}
 H_0=3\cdot2^{426},\qquad |F-F'|>4094\cdot 2^{-1369}.
\end{equation}
Their lower range includes \(M\le 2^k\) for \(k=\lfloor(H_0-\log3)/\log2\rfloor\). Their upper result concerns \(M\ge 2^{2^{8987}}\). The following are the parameters of their two nested lists of neighboring directions, called meshes.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Mesh & Sectors & Label cutoff & Log scale & Squared bound\\
\midrule
Coarse & 62,385 & \(2^{846}\)&\(2^{1700}\)&\(2^{856}\)\\
Fine & 69,960 & \(2^{896}\)&\(2^{1796}\)&\(2^{878}\)\\
\bottomrule
\end{tabular}
\end{center}
Their \S20.7 reports 1,945,975,305 coarse pairs and 221,443,430 fine pairs, with 221,442,582 fine pairs in the alternate enumeration. Here we ask only whether two heights can be equal. We keep their fine scale and test the entire fine triangle at squared bound \(2^{896}\). This increases the height parameter by \(2^{21}/3\). The main computational issue is how to find useful integer rows at this bound without starting a new reduction from scratch at every pair.

\lead{Dependencies.}The mesh design, use of logarithmic lengths and displacement test owe much to \cite{fang}. We derive the inequalities used here and regenerate the inputs. No finite decision, conjecture, upper theorem or asymptotic constant from these preprints is an input. We use elementary linear algebra, the classical evaluation \(\zeta(2)=\pi^2/6\) and the finite computations specified below.

\clearpage
\parthead{Sites, addresses and the Vieta tree}
A \emph{site} is an occurrence, with its triple retained even if another site might have the same maximum. Replace any one entry by the other root of its quadratic, a Vieta move. For fixed \(x\le y\), the two roots are positive integers whenever one is, and their product is \(x^2+y^2\). The polynomial evaluated at \(y\) and \(2y\) gives respectively
\begin{equation}
 x^2+(2-3x)y^2,\qquad x^2+(5-6x)y^2.
\end{equation}
Both are negative unless \(x=y=1\). Hence the new maximum \(M>2y\) has a unique downhill move to \(3xy-M<y\). The exception gives the triples \((1,1,1),(1,1,2)\). Replacing either smaller coordinate of a triple above the stem increases its maximum, as seen by applying the same test with the maximum fixed as the larger of the two retained entries. Each move preserves pairwise coprimality by reduction modulo a retained entry. Descent therefore proves pairwise coprimality everywhere and rules out ties above the stem. The two uphill choices are distinct. This proves the tree description, including the first fork at \((1,2,5)\).

Use a primitive column \(P=(p,q)^{\mathsf T}\), meaning \(0\le p\le q\), \(q>0\), \(\gcd(p,q)=1\). Its \emph{address} is \(p/q\). Give \(0/1,1/1\) the labels 1 and 2 and start with opposite label 1. A Farey pair \(U,V\) in increasing slope has \(\det(U,V)=-1\). Insert their sum, called the mediant. If the labels are \(m,n\), the opposite is \(o\), and \(w\) labels the sum, the rule and the new intervals are
\begin{equation}\label{rule}
 w=3mn-o,\qquad (m,w\,;\,n),\quad (w,n\,;\,m),
\end{equation}
where the last entry records the new opposite. These are exactly the two choices just proved. Both new determinants remain \(-1\). Write \(M(p/q)\) for the label and \(F(P)=F_{M(p/q)}\).

\lead{Primitive endpoint weights.}An integer matrix of determinant \(\pm1\) has an integer inverse. Thus each address in the closed interval has exactly one expression
\begin{equation}\label{weights}
 P=aU+bV,\qquad a,b\in\Z_{\ge0},\qquad \gcd(a,b)=1.
\end{equation}
Indeed the inverse preserves the gcd, and the cone condition is precisely nonnegativity. Subtract the smaller positive weight from the larger to pass to a child. Positive equal weights must be \((1,1)\), and a zero weight forces a unit endpoint. This terminating algorithm proves that every interior primitive address is inserted once. The construction is a bijection with sites before any assertion about their labels.

\lead{One descent in both languages.}The address \(2/5\) has root weights \((3,2)\), then \((1,2)\) in \([0,1/2]\) and \((1,1)\) in \([1/3,1/2]\). The successive inserted labels are \(5,13,194\). In the other direction, the triple \((5,13,194)\) gives \(3\cdot5\cdot13-194=1\), then \((1,5,13)\) gives \(3\cdot1\cdot5-13=2\), returning to the fork.

\clearpage
\parthead{The Kepler Markov number tree}
Keep the label of every fraction and change the parent rule. In the regular Kepler tree of \cite{kep,mod}, attach the stem \(0/1,1/1,1/2\) with labels \(1,2,5\). Below \(1/2\), the two children at every reduced \(0<p<q\) are given by the Kepler fraction rule \cite{mathar}
\begin{equation}\label{kepler}
 L(p,q)=(p,p+q),\qquad H(p,q)=(q,p+q).
\end{equation}
Here \(H(p,q)\) denotes the high child. The scalar \(H\) in \eqref{eq:height} always denotes the height cutoff. The parent of \(p/q\ne1/2\) in the open interval is the sorted pair of \(p,q-p\). The smaller denominator proves termination, and the side of \(1/2\) identifies the last move.

\plate{Kepler}{Same sites, different children.}{Read each disk as label above address. The common stem precedes the first fork. The highlighted 13, 169 and 194 distinguish the two rules. Letters on the lower tree stand for red, blue and orange. An edge has the same color when traversed backwards.}

\clearpage
\lead{Color and coordinate rules.}At each fork order the colors by the incoming edge, the \(L\) edge and the \(H\) edge. Call this ordered triple its frame. In the dicolor construction of \cite[\S3, Table 2]{mod}, superimpose three families of paths, called Meridians, joining consecutive integer sites. Combinatorially they are the paths using two colors at a time. Each physical edge lies on two families. The omitted family names its crossing edge, called a phasor. Red omits \(A1\), orange omits \(AA\), blue omits \(AB\). Thus \(2,5,29\) belongs to \(A1\), \(2,5,13\) to \(AA\) and \(13,5,29\) to \(AB\).

Color the stem \(R,B\) in order. At 5 use \(BRO\). For frame \((i,l,h)\) give the low and high children frames \((l,i,h)\) and \((h,i,l)\) respectively. This assigns every actual edge exactly once and gives three different colors at every fork. In the drawing keep the order of child formulas after \(L\) and reverse it after \(H\). The frame always lists the formulas in increasing numerator order, independently of their page positions. On the Vieta tree the rank of a child by label and the coordinate changed before reordering are separate choices of description.

For the coordinate version, regard a primitive column and its negative as equivalent. Give \((1,0),(0,1),(1,-1)\) label 1. Across a pair of determinant \(\pm1\) the two third vertices are the sum and difference. With \(m(u)\) denoting the label of a column, use
\begin{equation}
 m(u+v)=3m(u)m(v)-m(u-v).
\end{equation}
To see this defines a label, take the three intervals between the base rays on the line of unoriented directions. Choose signs of their ends so positive combinations lie in the interval. The difference is the third base ray up to sign. The subtraction argument of \eqref{weights} now works in each interval, with opposite vertices carried along by \eqref{rule}. In particular the sum of \((1,0),(0,1)\) has label 2. A unimodular change permuting the three base rays preserves labels by the same recursion.

The following representatives \(u\) are such changes of \((p,q)\).
\begin{center}\begin{tabular}{llllll}
\toprule
\(BRO\)&\(RBO\)&\(OBR\)&\(BOR\)&\(ROB\)&\(ORB\)\\
\midrule
\((p,q)\)&\((p,-p-q)\)&\((p+q,-p)\)&\((q,p)\)&\((q,-p-q)\)&\((p+q,-q)\)\\
\bottomrule
\end{tabular}\end{center}
A single edge of the indicated color acts on \(u\) by
\begin{equation}\label{colors}
 C_R=\begin{pmatrix}1&0\\-2&-1\end{pmatrix},\quad
 C_O=\begin{pmatrix}1&2\\0&-1\end{pmatrix},\quad
 C_B=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\end{equation}
Substituting \eqref{kepler} in the two updated frames gives \(C_lu,C_hu\) up to sign in each of the six columns. For example \(BRO\) gives \((p,-2p-q)\) and \((p+2q,-q)\). To recover the ordinary address from \((x,y)\), sort \(|x|,|y|,|x+y|\). The table gives \(p,q,p+q\). Each matrix squares to the identity, so the rule also gives the return to the parent. On the stem \(C_B(1,2)^{\mathsf T}=(1,-2)^{\mathsf T}\) and \(C_R\) then gives \((1,0)^{\mathsf T}\).

\lead{A worked word.}From 5 take red to 13 at \(1/3\), in frame \(RBO\). Orange takes \((1,-4)\) to \((-7,4)\), representing \(3/4\) in frame \(ORB\). Its label is \(3\cdot29\cdot2-5=169\). By contrast \(2/5\) has label \(3\cdot13\cdot5-1=194\) and Kepler word \(RBOB\) from 1. The Vieta children of 13 are 34 and 194.

\clearpage
\parthead{What the arrangement contributes}
The Kepler description keeps the integer address visible when the order of children changes. It gives a second way of checking the sites and a warning about the meaning of descent. For example the two children of \(1/3\) in \eqref{kepler} lie on opposite sides of \(1/2\). A subtree in that drawing need not be a single interval of slopes. The verifier uses the common primitive columns and the Farey subdivision of \eqref{rule}. The correction shared by its descendants follows the actual enclosing intervals. Neither tricoloring nor a congruence between return words is a separation test in this proof.

\lead{An independent generator.}A trace construction in the tradition of Cohn \cite{cohn} provides a useful check on the mutations, as in \cite[\S20.1]{fang}. Start at \(0/1,1/1\) with determinant-one matrices
\begin{equation}
 X=\begin{pmatrix}2&1\\1&1\end{pmatrix},\qquad
 Y=\begin{pmatrix}3&4\\2&3\end{pmatrix}.
\end{equation}
At a pair \(A_1,A_2\), insert \(A_1A_2\). The traces of \(X,Y,XY\) are \(3,6,15\). For a determinant-one matrix \(B\), the identity \(B^2=(\operatorname{tr} B)B-I\) gives
\begin{equation}
 \operatorname{tr}(A_1^2 A_2)
 =\operatorname{tr}(A_1)\operatorname{tr}(A_1A_2)-\operatorname{tr}(A_2)
\end{equation}
and the analogous rule for \(A_1 A_2^2\). Thus the trace divided by three is exactly the required label. Computing every matrix product independently of the scalar recursion checks both coordinates and labels.

\lead{The catenary.}Put
\begin{equation}
 R_M=\sqrt{(3M/2)^2-1},\qquad
 f_M(t)=\frac{M}{2R_M}(Q_M^t+Q_M^{-t}).
\end{equation}
Along either chain formed by retaining a label \(M\), the other labels satisfy \(u_{k+1}=3M u_k-u_{k-1}\). The roots are \(Q_M,Q_M^{-1}\). The sequence is a translate of \(f_M\), since in \(u_k=cQ_M^k+dQ_M^{-k}\) the Markov equation gives \(cd=M^2/(9M^2-4)\) and \(c,d>0\). Indeed \(u_0^2+u_1^2-3Mu_0u_1=-M^2\), and \(u_0>0\). We will use the two leading coefficients on opposite sides of a site to prove convexity directly. This is the rational form of a length phenomenon familiar from punctured tori \cite{rivin}.

\lead{Example.}Retain 5 and start with 1 and 13. The first Vieta move gives \(15\cdot13-1=194\). In addresses these three labels occur at \(0/1,1/3,2/5\), with the column \((1,2)\) added at each step. Along this one chain the trace formula and the catenary thus compute the same heights. The Kepler word leading to \(2/5\) travels through 29 instead. A recurrence for a fixed host cannot be transferred blindly across that change of path.

\clearpage
\parthead{From the Lagrange sum to a signed defect}
For a pair as in \eqref{rule}, define \(S\), the localized sum, and \(D\), a correction in trace coordinates, by
\begin{align}
 S(m,n)&=\frac{o}{mn}-\frac1{mQ_m}-\frac1{nQ_n},\\
 D&=3mn S(m,n)+\frac2{Q_m Q_n}.
\end{align}
Each summand at a label \(w\) has weight \(3-\sqrt{9-4/w^2}=2/(wQ_w)\). From \(ow=m^2+n^2\),
\begin{equation}\label{local}
 S(m,n)=\frac2{wQ_w}+S(m,w)+S(w,n).
\end{equation}
For the size of \(S\), put \(u=4/m^2,v=4/n^2\). The smaller root formula for \(o\) gives
\begin{equation}
 S=\tfrac12\big(\sqrt{9-u}+\sqrt{9-v}-\sqrt{9-u-v}-3\big)
 =\int_0^u\!\int_0^v\frac{dy\,dx}{8(9-x-y)^{3/2}} .
\end{equation}
Here \(m,n\) are distinct and \(9-u-v\ge4\). Thus \(0<S\le 1/(4m^2n^2)\). Each child product exceeds twice the old product since \(w>2\max(m,n)\). Summing this majorant over level \(k\) costs at most \(2^{-k}/(4m^2n^2)\). Iterating \eqref{local} therefore sums the entire open subtree with multiplicity.

Adding the two stem weights to \(S(1,2)\) gives \(4-\varphi-\sqrt2\), where \(\varphi=(1+\sqrt5)/2\). This calculation localizes the arithmetic tree identity of Bowditch \cite{bow} in the setting of McShane's identity \cite{mc}. Gaster and Loustau \cite{gl}, using the connection with the spectrum \cite{sch}, characterize uniqueness by the same total over \emph{distinct} Markov numbers. A repeated occurrence increases the occurrence sum relative to that distinct sum. Computing the former alone cannot detect this difference.

\lead{The identity used below.}Put \(P_0=Q_mQ_n\) and \(J=6w-9mn=3(w-o)>0\). Expansion using \(Q_m+Q_m^{-1}=3m\) gives
\begin{equation}\label{D}
 P_0+P_0^{-1}=3w+D,\qquad
 D=\frac{\sqrt{J^2+16}-J}{2}=\frac8{\sqrt{J^2+16}+J}.
\end{equation}
Indeed \(2(P_0+P_0^{-1})=9mn+\sqrt{(9m^2-4)(9n^2-4)}\), and the radicand is \(J^2+16\) by the Markov equation. Substitution of \(o=3mn-w\) gives the stated expression in \(S\). In particular \(F(U)+F(V)>F(U+V)\).

\clearpage
\parthead{Interpolation on a closed cone}
\begin{lemma}\label{interpolation}
With \eqref{weights} and \(j=\min(a,b)\), the exact deficit has the form
\begin{equation}\label{signed}
 aF(U)+bF(V)-F(P)=je,\qquad
 \frac{D}{3w+D}\le e\le\frac{D}{3w-3\max(m/Q_n,n/Q_m)} .
\end{equation}
Also \(F(P)>0.962q\). At \(j=0\) the deficit is zero.
\end{lemma}
\begin{proof}\renewcommand{\qedsymbol}{}
On rational slopes put \(g(p/q)=F(P)/q\). Inserting a mediant strictly lowers the polygonal interpolant there by \eqref{D}. To prove convexity, fix an interior mediant \(W\) of label \(M\), originally between columns \(U_0,V_0\) of labels \(u,v\). Its neighbors after further subdivision are \(U_0+kW,V_0+lW\) for nonnegative \(k,l\). In the two recurrences the leading coefficients are
\begin{equation}
 \alpha=\frac{Q_Mu-v}{Q_M-Q_M^{-1}},\qquad
 \beta=\frac{Q_Mv-u}{Q_M-Q_M^{-1}},\qquad
 \alpha\beta=\frac{Q_M M^2}{9M^2-4}>\frac{Q_M}{9}.
\end{equation}
The product follows by expansion and \(u^2+v^2=3Muv-M^2\). The quantity \(F(U_0+kW)-kF(W)\) decreases by \eqref{D} to \(\log(3\alpha)\), since \(Q_t/(3t)\to1\). The other limit is \(\log(3\beta)\). Hence the sum of the two neighboring heights exceeds \((1+k+l)F(W)\). As the neighboring columns sum to \((1+k+l)W\), division by their denominators gives the chord inequality at \(W\). The slopes of each finite interpolant increase. Every finite set of rational addresses occurs in one subdivision, proving convexity on the rationals.

Along \((1,k)\) the initial labels at \(k=0,1\) are 1,2. The secant slope from zero tends to
\begin{equation}
 \lim_{k\to\infty}\big(F(1,k)-kF(0,1)\big)
 =\log\frac{3(2-Q_1^{-1})}{Q_1-Q_1^{-1}}
 =\log\frac{3\varphi}{\sqrt5}>0.
\end{equation}
Here \(F(p,q)\) abbreviates \(F((p,q)^{\mathsf T})\). Thus \(g\ge\log Q_1>0.962\).

At the mediant, integrating the derivative of \(e^t+e^{-t}\) from \(F_w\) to \(\log P_0\) shows that the deficit is at least \(D/(3w+D)\). On either child the interpolant through the mediant dominates \(g\). In homogeneous coordinates its reduction from the old chord is the mediant deficit times \(j\), proving the lower estimate.
\end{proof}
\clearpage
\noindent\emph{Proof continued.}
For \(a\ge b>0\), take the limiting secant at \(U\) through \(kU+V\). The recurrence with initial labels \(n,w\) gives
\begin{equation}
 I=\lim_{k\to\infty}(F(kU+V)-kF(U))
   =\log\frac{3(w-n/Q_m)}{Q_m-Q_m^{-1}} .
\end{equation}
The secant in homogeneous coordinates takes value \(F(U)\) at \(U\) and \(F(kU+V)-kF(U)\) at \(V\). For \(k>a/b\) its extension lies below \(g\) at the slope of \(P\), by convexity. Thus \(F(P)\ge aF(U)+bI\). Direct use of \eqref{D} yields
\begin{equation}
 F(V)-I=\log\left(1+\frac{D}{3w-3n/Q_m}\right)\le\frac{D}{3w-3n/Q_m}.
\end{equation}
Exchange the ends for \(b\ge a\). This finishes Lemma~\ref{interpolation}.\hfill\(\square\)

\plate{Correction}{Analytic envelope and integer transfers.}{The points use all positive coprime weights with \(a+b\le31\). Shading shows \eqref{signed} divided by \(a+b\) and scaled by 1,000. Panel B follows the same site as the intervals shrink. Each \(\kappa\) is local to its own insertion, as defined in \eqref{kappa}.}

\clearpage
\parthead{The finite mesh and the error budget}
Retain an insertion exactly when \(w\le 2^{896}\). Otherwise keep the enclosing closed interval as a leaf, or fine sector. This stops, since every inserted maximum more than doubles the previous one along a branch. Monotonicity prevents missed smaller descendants. The two initial endpoints remain. Denote successive endpoints by \(P_i=(p_i,q_i)^{\mathsf T}\), starting at index 0, and put
\begin{equation}\label{scale}
 A=2^{1796},\qquad d_i=\operatorname{round}(A F(P_i)),\qquad
 C(P)=a d_i+b d_{i+1}.
\end{equation}
The matrix traversal checks 69,961 endpoints, 69,959 insertions and 69,960 leaves. For each leaf the check gives \(q_i+q_{i+1}\ge354\), \(q_i,q_{i+1}\le645\), and \(\max(m,n)>100\). For the rounded integers both directed MPFR evaluations of \(A\operatorname{arcosh}(3M/2)\), at 2,120 bits, lie strictly between \(d_i\pm1/2\). The argument is exact dyadic input.

\lead{A numerical inequality with rational slack.}Suppose \(m\le n\), so \(n>100\). Let \(t=w/(mn)\), the larger root of \(t^2-3t+m^{-2}+n^{-2}=0\). At \(2.6179\) the polynomial is negative even with constant \(1.0001\). Therefore
\begin{equation}
 \frac{o}{w}=\frac3t-1<0.146,\qquad
 \frac{\max(m/Q_n,n/Q_m)}{w}
 =\frac1{tmQ_m}<0.146 .
\end{equation}
The last inequality uses \(Q_m\ge Q_1>2.6179\). By \eqref{D}, \(D<4/J\), so Lemma~\ref{interpolation} gives
\begin{equation}
 e<\frac4{9(0.854)^2 w^2}<\frac{0.61}{w^2},\qquad Ae<9.76 .
\end{equation}
Here the first bound concerns fine sectors and \(A/2^{1792}=16\). Rounding each endpoint once gives
\begin{equation}\label{budget}
 -\tfrac12(a+b)\le C(P)-AF(P)\le\tfrac12(a+b)+9.76j,\qquad
 |C(P)-AF(P)|<0.53 F(P).
\end{equation}
Indeed \(q\ge |a-b|+354j\), and the larger of \(0.5/0.962\) and \(10.76/(354\cdot0.962)\) is less than \(0.53\). This accounts for pure endpoint weights even in the two outermost intervals. A bound using only a typical denominator would miss precisely those cases.

\clearpage
\lead{Closed intervals matter.}Index the sectors from 0 through \(N-1\), \(N=69{,}960\). Sector \(i\) includes both \(P_i,P_{i+1}\). At a shared endpoint one representation has weights \((0,1)\) and the next has \((1,0)\). Their common integer height is the same \(d_{i+1}\). Use the unordered pair of sectors, allowing equality. The first and last sectors are \([0,1/645]\) and \([352/353,1]\).

\plate{Coverage}{The finite domain.}{Panel A bins the actual left endpoints in half-open intervals of width \(1/50\). Panel B shows the three cases in a smaller triangular array, with counts for the full mesh at right. The axes are sector indices increasing down and to the right.}

Every two sites are in at least one such comparison. Overlap is harmless since the test below retains the original vector displacement. The comparisons touching either outer sector total \(2N-1=139{,}919\), including two diagonal and two adjacent comparisons. This is an overlapping statistic. In all there are \(2{,}447{,}165{,}820\) pairs of different sectors. The exhaustive domain has size
\begin{equation}
 N+(N-1)+\frac{(N-1)(N-2)}2
 =\frac{N(N+1)}2=2{,}447{,}235{,}780.
\end{equation}
A contact with a boundary ray requires no extrapolation from a nearby open cone. The subsequent count, by contrast, deliberately discards all these rays to give a lower bound.

\clearpage
\parthead{An exact lattice obstruction}
Given two sectors, take their set of distinct endpoint indices \(I\) in increasing order. Its size \(n\) is 2, 3 or 4. Let \(\mathbf e_i\) denote the corresponding coordinate vectors of \(\mathbb R^n\). A lattice is the set of integer combinations of a linearly independent list. Use the rows
\begin{equation}\label{rows}
 b_i=(q_i\mathbf e_i,d_i),\qquad
 B(z)=\sum_{i\in I}z_i b_i,\qquad \rho(z)=\sum_{i\in I}z_i P_i .
\end{equation}
For example, two adjacent sectors have three endpoints. In their natural order the coefficient list is \((a,b-c,-d)\). At the common endpoint it becomes \((0,0,0)\). More generally the three columns in the address plane satisfy an integer relation even though the three lattice rows are independent. This is the reason to track displacement throughout enumeration.

The two-component column \(\rho\) records the change of address. Distinct primitive addresses cannot have the same column.

\begin{lemma}\label{short}
A collision of different sites at height \(h\le H\) gives a vector satisfying
\begin{equation}\label{cap}
 \rho(z)\ne0,\qquad \|B(z)\|^2< T,\qquad T=4H^2=2^{896}.
\end{equation}
\end{lemma}
\begin{proof}
Take the nonnegative weight pairs \((a,b),(c,d)\) of \eqref{weights}, with gcd one separately. Assign \(a,b,-c,-d\) to the corresponding indices, adding entries at any common index. Then \(\rho=P-P'\). Since \((x-y)^2\le x^2+y^2\) for \(x,y\ge0\), merging cannot increase the horizontal squared norm. On each side the sum of weighted denominators is the site denominator, less than \(h/0.962\). For each pair the sum of the two squares is at most the square of that pair's sum. The last coordinate is \(C(P)-C(P')\), with the common height cancelling. By \eqref{budget},
\begin{equation}
 \|B(z)\|^2\le\big(2/0.962^2+1.06^2\big)H^2<4H^2 .
\end{equation}
\end{proof}

\lead{Squared volume.}The Gram matrix consists of all pairwise dot products of the rows. Its determinant is the squared volume of their parallelepiped. Factoring \(q_i\) from each row and column leaves the identity plus a rank-one matrix with sole nonzero eigenvalue \(\sum(d_i/q_i)^2\). Consequently
\begin{equation}\label{det}
 \area=\det(\langle b_i,b_j\rangle)_{i,j\in I}
 =\left(\prod q_i\right)^2\left(1+\sum (d_i/q_i)^2\right).
\end{equation}
For \(n=4\) we have \(d_i>0.96A q_i\), giving \(\area>3A^2(\prod q_i)^2\). This last simplification is used only on separated sectors.

\clearpage
\begin{lemma}\label{vol}
Let \(n=4\). Suppose four independent lattice rows have squared lengths \(L_1\le L_2\le L_3\le L_4\). The following suffices to rule out \eqref{cap}:
\begin{equation}\label{quick}
 L_2L_3L_4\le 3\left(\prod q_i\right)^2 2^{2696}.
\end{equation}
\end{lemma}
\begin{proof}
Complete a putative nonzero shorter vector to an independent list with three of the four rows. The integer coefficient determinant is nonzero, so squared volume is at least \(\area\). By orthogonal projection it is less than \(T L_2L_3L_4\le 3A^2(\prod q_i)^2\), since \(2696=2\cdot1796-896\). This contradicts \eqref{det}. The proposed rows may generate a proper sublattice.
\end{proof}

\plate{Volume}{Why independent rows suffice.}{In A the basis is \(u=(3,1)\), \(v=(-1,5/2)\). At least one side completes any nonzero vector. In B, four matched collections from the original calculation compare full products with the outward rounding described below. The tests produced identical decision hashes. These times describe the original implementation, excluding the independent full replay.}

\clearpage
\parthead{Exact enumeration when volume does not decide}
For the diagonal and adjacent pairs, and whenever \eqref{quick} fails or the proposals lack a proof of independence, we solve a small integer problem exactly. It suffices to rule out \emph{all} vectors in \eqref{cap}. This relaxation drops the sign and coprimality constraints and can make a test inconclusive. The computation checks that the relaxation succeeds throughout.

Obtain candidate shorter rows by lattice reduction \cite{lll}. With \(B\) the original row matrix, check entry by entry that the result \(R=ZB\) for an integer square matrix \(Z\) and that \(|\det Z|=1\). The inverse then has integer entries. This check ensures that enumeration visits the full lattice, a stronger requirement than in Lemma~\ref{vol}. The quality of the reduction affects speed.

\lead{Integer recursion.}We detail a form of short-vector enumeration \cite{fp}. Write \(G=RR^{\mathsf T}\). The squared length of coefficients \(y\) is \(y^{\mathsf T}Gy\). Minimize successively over the initial real variables, leaving a quadratic form \(M/s\) on the remaining ones, initially \(G/1\). For positive pivot \(g\), use
\begin{equation}\label{schur}
 M=\begin{pmatrix}g&v^{\mathsf T}\\v&D_0\end{pmatrix},
 \qquad (M',s')=\big((gD_0-vv^{\mathsf T})/s,\,g\big).
\end{equation}
Completing the square gives this update. To see integrality, after \(k\) eliminations \(s\) is the determinant of the leading \(k\)-square block (empty determinant 1). Border that block by the chosen remaining row and column. Subtracting the leading-row combination to zero out the border row on the first \(k\) columns shows that its determinant is \(s\) times the corresponding entry of the minimized form. These bordered determinants are precisely \(M\). The next \(s'\) is the next leading determinant, proving exact divisibility inductively. All pivots are positive by independence.

Now assign the variables in reverse order. Given fixed suffix \(c\), a necessary inequality on the next integer \(x\) is
\begin{equation}\label{reverse}
 (gx+v^{\mathsf T}c)^2\le (v^{\mathsf T}c)^2+g\{(T-1)s-c^{\mathsf T}D_0c\}.
\end{equation}
The integral bound \(T-1\) uses strictness in \eqref{cap}. A negative right side prunes the branch. Otherwise the integer square root and outward inclusion of both allowed endpoints specify the exact integer interval. At the last step the test is sufficient for length as well. If every unassigned row has displacement zero and the fixed suffix contributes zero displacement, the entire branch is irrelevant. This avoids enumerating large families in the kernel of \(\rho\), especially at adjacent sectors. Every other complete vector is checked for \(\rho\ne0\).

\lead{Endpoint conventions in the recursion.}If \(w\) is the integer square root on the right of \eqref{reverse} and \(u=v^{\mathsf T}c\), loop from \(-\lfloor(w+u)/g\rfloor\) through \(\lfloor(w-u)/g\rfloor\), including each end. These expressions use floor division even for a negative numerator. When the suffix is empty the two terms containing \(c\) are zero. A vector of length squared exactly \(T\) is outside the search.

\clearpage
\parthead{Sharing the work of finding rows}
An insertion has a discrete correction
\begin{equation}\label{kappa}
 \kappa=d_U+d_V-d_{U+V}.
\end{equation}
For signed endpoint coefficients \((a,b)\) let \(z\) be the entire last coordinate, possibly including another sector. On the two child intervals update the indicated entries by
\begin{align}
 (a,b,z)&\longmapsto(a-b,b,z-b\kappa) &&\text{on }[U,U+V],\\
 (a,b,z)&\longmapsto(a,b-a,z-a\kappa) &&\text{on }[U+V,V].
\end{align}
Here brackets denote the interval of slopes. For example \((a-b)U+b(U+V)=aU+bV\). Expanding the new last coordinate proves the formula without any approximation. The coefficient transformations are unimodular. For the actual nonnegative weights, the containing child is the one subtracting the smaller weight, so along the path to a leaf
\begin{equation}\label{path}
 C(P)=a d_U+b d_V-\sum_s\kappa_s\min(a_s,b_s).
\end{equation}
At equality either branch gives the same endpoint. Figure~\ref{fig:Correction}B illustrates the three subtractions leading to \(2/5\). For arbitrary proposed rows one must use the chosen child's formula, even when the signed minimum would choose incorrectly.

\lead{Two intervals at a time.}Start with four unit coefficient rows and their last coordinates. While either interval admits subdivision, choose the larger bit length of the absolute corrections among available splits. Traverse both children, copying the parent rows before changing them. The resulting rectangles partition the descendant pairs. Approximate reductions act on the unscaled coefficients and a progressively rescaled last coordinate. The implementation typically lowers the shift by 30 bits per step, stopping at the larger of 9 and the pending correction bit length plus two, then at 9 in a leaf. Failed proposals allow a restart. The purpose is to share early reduction steps across many leaves whose logarithms have common leading bits.

\lead{The acceptance boundary.}For every separated leaf the new checker reads only four integer coefficient rows. It reconstructs \(B(z)\) directly from \eqref{rows}, ignoring the propagated last coordinate. It starts with the zero parity mask and adjoins all sums modulo two with each successive row. Sixteen distinct masks imply an odd coefficient determinant. The checker multiplies the largest three exact squared lengths and applies \eqref{quick}. Every other outcome invokes \eqref{reverse}. Thus an error in choosing a shift or a poor proposal cannot itself certify a pair.

\clearpage
\parthead{Two accelerations in the original calculation}
We give the common-sector argument because it explains why a single short-vector calculation can sometimes handle more than one cone. The final replay also checks all component pairs individually.

\lead{A common lattice.}Take two sibling leaves with outer ends \(U,V\) and center \(U+V\). The correct center for an address is \(ad_U+bd_V-\kappa j\), and the child weights have sum \(\max(a,b)\). Put \(W_i=\lfloor d_i/A\rfloor-1\) at each outer end. Use this test only for separated intervals, \(W_i\ge1\), \(\kappa>3\) and \(A(W_U+W_V)\le d_{U+V}-12\). Also \(AW_i\le d_i-12\). Set
\begin{equation}
 r=\max\left\{\left\lceil\frac{11}{W_U}\right\rceil,
 \left\lceil\frac{11}{W_V}\right\rceil,
 \left\lceil\frac{\kappa+11}{W_U+W_V}\right\rceil\right\}.
\end{equation}
The absolute fine error is at most 11 times the sum of child weights by \eqref{budget}. Using \(a-j,b-j,j\) copies of \(U,V,U+V\) in the child description gives
\begin{equation}\label{common}
 aW_U+bW_V<F(P),\qquad
 -F(P)\le ad_U+bd_V-AF(P)\le rF(P).
\end{equation}
For the first inequality each copy saves at least 12 in scaled units before an error of at most 11. For the second, charge at most 11 to a pure copy and \(\kappa+11\) to a common copy, using \eqref{budget} for the lower side. A single leaf with positive \(W_i\) uses \(r=11\) and zero correction.

For two such intervals take \(E=1+\max(r,r')\) and replace the horizontal \(q_i\) of \eqref{rows} by \(EW_i\), keeping the outer \(d_i\). At a collision the signed errors subtract, so the last coordinate has absolute value at most \(Eh\), while each horizontal pair has norm strictly less than \(Eh\). Thus the squared length is strictly below \(3(EH)^2\). Enumerate up to simultaneous sign, requiring both nonnegative physical pairs and both gcds equal to one. After correction, \(|C(P)-C(P')|>11(a+b+c+d)\) excludes a candidate. Equality does not. Any inconclusive outcome may be split into its component comparisons.

This explains why a correction is needed even with two adjacent leaves. The chord through the outer ends can miss by a multiple of \(\kappa\). Treating that difference as ordinary endpoint rounding would lose the guarantee in \eqref{common}.

\lead{What was actually shared.}The 317 sibling pairs used in the original run were each tested against all 69,960 individual sectors. Of 22,177,320 such queries, 22,125,740 were resolved together and 51,580 were split. These are workload counts. They include reverse comparisons and overlap the interval in the next table. Only the disjoint accounting in the table contributes to coverage.

\lead{A longer-subtree experiment.}One can carry \eqref{path} farther, charging the accumulated discrepancies at the descendant endpoints to a common outer cone. In one sample 100 of 617 rectangles passed together, covering 995 comparisons. The shared calculation on three timing samples took 9.98 worker seconds against 9.84 for ordinary traversal, including checks. The longer-subtree experiment earned zero production credit. The complement used ordinary traversal, signed interpolation, the propagated integer test and exact fallback. No test of the eight two-wing return words is needed.

\clearpage
\lead{An upper bound from ten leading bits.}The other acceleration is for a separated leaf. The original run retained the vertical identity by the integer transfers. For a nonzero entry magnitude \(x\) in a row, let \(b\) be its bit length and \(q\) its multiplier, with multiplier 1 in the last column. Let \(m\) be the maximum of \(b+\operatorname{bitlength}(q)\) over the row, taking zero bit length for zero. Use
\begin{equation}
 t=\lfloor x\,2^{10-b}\rfloor+1,\qquad
 y=\left\lceil tq\,2^{b-m}\right\rceil,\qquad
 L\le 2^{2m-20}\sum y^2 .
\end{equation}
Here \(L\) is the true squared length and zeros contribute zero. Indeed \(xq<2^{m-10}y\). Since \(t\le1024\) and \(q<2^{m-b}\), \(y\le1024\), and the sum of five squares is below \(2^{23}\). Three such sums need fewer than 70 bits. Using the three largest row bounds in \eqref{quick} is safe by monotonicity. The matched timings in Figure~\ref{fig:Volume} include the sampled audit. Of 425,839 comparisons, 425,806 passed the shortcut and 21 reached enumeration. A failed shortcut first goes to full arithmetic. The new replay uses exact products throughout.

\parthead{Accounting for every comparison}
The frozen calculation divided the domain into four disjoint parts. In the order shown, remove each row set from the remaining indices, crediting all pairs touching it. With \(n\) indices left, removing \(b\) credits \(bn-b(b-1)/2\).
\begin{center}
\begin{tabular}{lrr}
\toprule
First applicable set & Sectors & Unordered comparisons\\
\midrule
Interval \([1/2,26/45]\) & 4,783 & 323,182,527\\
317 sibling pairs & 634 & 41,121,557\\
Further single rows & 8 & 516,316\\
Complement & 64,535 & 2,082,415,380\\
\midrule
Total & 69,960 & 2,447,235,780\\
\bottomrule
\end{tabular}
\end{center}
The audit reconstructs the mask of retained indices, their ordering, every block hash and every exception position. The complement had 2,083,109,080 visits, including 693,700 reverse visits. Across the four parts the audit expands all reported exceptions into 843,092 distinct leaf pairs and enumerates them again at \(H\). Stronger local thresholds play no role in the theorem.

\clearpage
\lead{A new partition with no prior credits.}Starting at the full interval, split at its mediant while its width in leaf indices exceeds 39. This gives 5,585 contiguous groups in increasing slope order. For each group \(i\) take the Cartesian product with each group \(j\ge i\). In a diagonal block retain only the orientation with first sector index no larger than the second. For group widths \(n_i\), the count is exactly
\begin{equation}
 \sum_i\left\{\frac{n_i(n_i+1)}2+n_i\sum_{j>i}n_j\right\}
 =\frac{N(N+1)}2.
\end{equation}
For each batch of at most 192 opposite groups the program outputs the actual sector indices with each decision. It checks range and verifies that every position in the full Cartesian rectangle is visited exactly once before removing reverse visits. Each recorded decision array can be reconstructed from the list of exceptional positions and its default value. A separate checker derives the partition from address sums and reconstructs all these arrays and their digests.

\input{counts_v1.tex}

\lead{Conclusion of the exclusion.}Each determinant success rules out a nonzero vector by Lemma~\ref{vol}. Every remaining comparison has no short vector of nonzero displacement by the exhaustive test \eqref{reverse}. In particular we make no independence assumption about coincident endpoints. Lemma~\ref{short} excludes a collision in every comparison. The address bijection proves injectivity up to \(H\). Any other occurrence of a covered maximum would have exactly its height and so would have been included.

\lead{Scope of the check.}The two calculations share the input table and code for suggesting reductions. The replay regenerates the table independently, changes the partition, and uses new acceptance and enumeration code. In particular it does not rely on the correctness of the earlier shared-sector implementation. The archive retains the decisions and their hashes, rather than billions of proposed matrices. Checking the hashes verifies accounting and file integrity. Repeating the numerical exclusion requires the full run described at the end of the paper.

\clearpage
\parthead{Counting distinct initial values}
Define upper endpoint heights \(X_i=(d_i+1)/A>F(P_i)\). In sector \(i\), put \(X=X_i,\ Y=X_{i+1}\). Every positive coprime pair satisfying \(aX+bY\le H\) has \(F(P)<H\) by Lemma~\ref{interpolation}. Interiors are disjoint, and the preceding exclusion has already established distinctness.

Let \(T_{X,Y}(t)\) count positive integral pairs in this triangle without the coprimality requirement. Attach a unit square down and left from each such point. The squares have disjoint interiors and lie in the triangle. They cover the triangle cut at \(t-X-Y\) up to edges, by rounding each coordinate up. Thus
\begin{equation}
 \frac{t^2}{2XY}-t\left(\frac1X+\frac1Y\right)
 \le T_{X,Y}(t)\le\frac{t^2}{2XY}.
\end{equation}
The lower bound is nonpositive if the smaller triangle is empty. Let \(\mu(k)\) vanish on multiples of squares of primes and equal \((-1)^r\) on products of \(r\) distinct primes. Summing \(\mu\) over divisors of a gcd selects gcd one by inclusion and exclusion. As \(X+Y>1\), the exact primitive count is
\begin{equation}
 \sum_{k=1}^H\mu(k)T_{X,Y}(H/k).
\end{equation}
The harmonic sum is at most \(1+\log H\), and \(\sum_{k>H}k^{-2}\le1/H\). Replacing the sum by \(3H^2/(\pi^2XY)\), using \(\sum\mu(k)/k^2=1/\zeta(2)\), costs at most
\begin{equation}
 H\left(\frac{2(1+\log H)}{0.962}+\frac{1}{2\cdot0.962^2}\right)<1000H.
\end{equation}
For an entirely rational bound take \(S_n(x)=\sum_{j=0}^{n-1}(-1)^j/((2j+1)x^{2j+1})\) and \(\pi_+=4(S_{41}(2)+S_{41}(3))\). The tangent addition formula gives \(\arctan(1/2)+\arctan(1/3)=\pi/4\). Alternating remainders make \(\pi_+>\pi\). The reported lower integer is
\begin{equation}\label{rank}
 N_*=\sum_{i=0}^{N-1}\left(\left\lfloor\frac{H^2}{10^{30}}
 \left\lfloor\frac{3\cdot10^{30}}{\pi_+^2 X_iX_{i+1}}\right\rfloor\right\rfloor-1000H\right).
\end{equation}
Exact division gives \(N_*>2.38679645254796\times10^{268}\). The independent choice \(16S_{25}(5)-4S_{24}(239)\) gives the same stated precision by Machin's formula. All rounding lowers the count. Since \(M\mapsto F_M\) is strictly increasing, the covered values form an initial segment. This proves Theorem~\ref{main}.\hfill\(\square\)

\clearpage
\parthead{Reproduction and limitations}
The accompanying version 1 package provides a short integrity check and a full computation. The following order separates the mathematical checks from the comparison with the older archive.

\lead{Inputs.}Run \texttt{tree18.py} on the supplied endpoint table. The regenerated tree and rays must match the recorded hashes. Then \texttt{input20.py} checks the matrix traversal, mediants, terminal conditions, log rounding, inequalities and the two rank calculations. The exact integers in \texttt{inputs20.json} are lower bounds. The companion \texttt{kepler20.py} checks all six frame transitions and reverses the interior endpoint addresses.

\lead{Numerical proof.}The program \texttt{generate20.py} builds the traversal with the acceptance routine in \texttt{leaf20.hpp}. This routine tests independence and \eqref{quick} with GMP integers. In \texttt{audit20.py}, the routine \texttt{enumerate20} verifies the change of basis proposed by fpylll and implements \eqref{schur}--\eqref{reverse} using Python integers. The checker \texttt{verify20.py} requires an empty list of unresolved vectors in every group. It also validates the decision counts and every block digest. One may substitute different proposal code if every acceptance is proved afresh. Such a substitution can change the number of fallbacks.

\lead{Historical comparison.}The additional program \texttt{frozen20.py} checks the previous archive, including the subsets removed from its complement. This addresses bookkeeping in the earlier calculation. The unmasked run is sufficient for the theorem. Neither run is a reproduction of the separate two-mesh computation of \cite{fang}.

The original script \texttt{replay19.sh} distinguishes \texttt{verify} (checksums and receipts), \texttt{audit} (masks, contacts, flagged exceptions and sampled arithmetic on the complement) and \texttt{all 9} (a complete original rerun including the earlier layers with nine workers). The new full numerical replay follows the unmasked partition instead of invoking \texttt{all 9}. The separate audit ledger records the commands executed.

\lead{Limitations.}This is a finite computer-assisted argument. It depends on the stated algorithms, their implementations, integer and directed-rounding libraries, compiler and hardware. No proof-assistant formalization is asserted. The calculation does not establish the positive quantitative gap of \cite{fang} at the higher cutoff or settle the conjecture beyond the stated segment.

\lead{AI assistance.}OpenAI systems assisted substantially in the mathematical investigation, including developing and testing arguments, writing and running the verifier and its checks, examining source material, drafting the exposition and producing the figures. Independence of a check here refers to a distinct calculation or implementation as specified, with shared components disclosed. It conveys no claim of independent human verification.

\end{document}

%% file: counts_v1.tex
\begin{center}
\begin{tabular}{lr}
\toprule
Replay category & Count\\
\midrule
All rectangular visits & 2,448,049,727\\
Reverse visits discarded & 813,947\\
\midrule
Independent-row test passed & 2,446,714,244\\
Separated pairs enumerated & 381,617\\
Same-sector pairs enumerated & 69,960\\
Adjacent pairs enumerated & 69,959\\
\midrule
Unique comparisons & 2,447,235,780\\
Unresolved & 0\\
\bottomrule
\end{tabular}
\end{center}